\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,microtype}
\usepackage[margin=1.05in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{rgb}{0.08,0.21,0.40}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A Cantor set in the Dirichlet spectrum of the planar p-Laplacian},pdfauthor={Xuyang Peng}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathbb D}
\newcommand{\Y}{\mathcal Y}
\newcommand{\X}{\mathcal X}
\newcommand{\E}{\mathcal E}
\newcommand{\B}{\mathcal B}
\newcommand{\Z}{\mathcal Z}
\newcommand{\av}[2]{\mathop{\mathrm{avg}}_{#1}#2}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dd}{\,dx}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\curl}{\operatorname{curl}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\capP}{\operatorname{cap}_p}
\newcommand{\essinf}{\operatorname*{ess\,inf}}
\newcommand{\familyc}{\mathrm{fam}}
\newcommand{\spec}{\operatorname{Spec}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{A Cantor set in the Dirichlet spectrum\\ of the planar \texorpdfstring{$p$}{p}-Laplacian}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For every $p<2$ sufficiently close to $2$, we construct a bounded connected planar domain on which the scalar Dirichlet $p$-Laplacian has a Cantor set of eigenvalues strictly between the second and third Krasnoselskii genus levels. The domain can be a disk with countably many closed disks and their single accumulation point removed. The eigenfunctions have two nodal domains and admit a continuous choice in both the energy and uniform norms. At the same fixed exponent, finitely perforated disks with circular boundary components admit arbitrarily many distinct eigenvalues in this gap. We minimize the Rayleigh quotient with two prescribed moments. Small holes near a moving nodal line allow us to split a degenerate critical point into two at different energies. The proof estimates the minimum, its multiplier and a constrained quadratic form separately.
\end{abstract}

\section{Introduction}

Let $\Omega\subset\R^2$ be a bounded domain, $1<p<\infty$. Denote by $\spec_p(\Omega)$ the set of $\lambda\in\R$ such that
\begin{equation}\label{eq:eig}
 \int_\Omega |Du|^{p-2}Du\cdot D\varphi
   =\lambda\int_\Omega |u|^{p-2}u\varphi
 \qquad(\varphi\in W^{1,p}_0(\Omega))
\end{equation}
for some nonzero real $u\in W^{1,p}_0(\Omega)$. These are the critical values of
\[
 R(v)=\frac{\int_\Omega |Dv|^p}{\int_\Omega |v|^p}.
\]
For $j\ge1$ let $\Lambda_j=\Lambda_j(p,\Omega)$ be the infimum of $\max_K R$ over compact symmetric subsets $K$ of $W^{1,p}_0(\Omega)\setminus\{0\}$ of Krasnoselskii genus at least $j$. The genus is the least $m$ admitting a continuous odd map $K\to\R^m\setminus\{0\}$, with value $+\infty$ if there is no such $m$.

Lindqvist asked whether one can enumerate all the eigenvalues and whether the spectrum is discrete \cite[\S5]{Lin}, \cite[\S1]{OW}. The variational sequence $\Lambda_j$ tends to infinity. For the linear problem it accounts for the entire spectrum. For the pure $p$-Laplacian, Bobkov \cite[Theorem 1.1]{Bob} proved that for $p>2$ sufficiently close to $2$, on rectangles sufficiently close to a square with unequal sides, at least one of two reflected half-rectangle eigenvalues lies outside this sequence. He distinguished the questions of discreteness and countability from this failure of exhaustion.

\begin{thm}\label{thm:main}
Given $b>0$, there is $p_b<2$ such that for each $p_b<p<2$ there is a bounded connected domain $\Omega$ of the form
\[
 \D\setminus\Big(\{0\}\cup\bigcup_{j\ge1}\overline B_{h_j}(P_j)\Big),
 \qquad \sum_j 2\pi h_j<b .
\]
Here $\D$ is the open unit disk. The closed disks are disjoint, contained in $\D\setminus\{0\}$, and accumulate only at $0$. There is a Cantor set
\[
 K\subset \spec_p(\Omega)\cap(\Lambda_2,\Lambda_3).
\]
There are solutions $u_\lambda$ of \eqref{eq:eig} with $\norm{u_\lambda}_p=1$, depending continuously on $\lambda\in K$ in $W^{1,p}_0(\Omega)$ and in $C(\overline\Omega)$. Each vanishes everywhere on the boundary and has exactly two nodal domains.
\end{thm}

\begin{thm}\label{thm:finite}
For the same $b$ and $p$, and each integer $n\ge1$, there is a unit disk with at most $10n+18$ disjoint interior closed disks removed, of total inner circumference less than $b$, for which
\[
 \#\big(\spec_p(\Omega)\cap(\Lambda_2,\Lambda_3)\big)\ge n.
\]
The indicated eigenvalues have eigenfunctions with exactly two nodal domains.
\end{thm}

Thus a single variational gap can contain continuum many distinct eigenvalues. In Theorem~\ref{thm:main} the boundary is real analytic away from one point. In Theorem~\ref{thm:finite} the domain varies with $n$. The question of a finite accumulation point on a single smooth bounded domain remains open in this work. We also give a rectangular version in which the perimeter budget can be prescribed after fixing $p$.

\subsection*{Related constructions and the mechanism of the proof}
Binding and Rynne \cite[Theorem 7.1]{BR} produced arbitrarily many non-variational eigenvalues for a Neumann problem by varying a positive weight. In dimension two they lift weighted periodic modes to a fixed annulus. In Theorem~\ref{thm:finite} we vary the geometry, keep unit weight and impose Dirichlet data. All the extra values lie in a single low variational gap.

Brasco and Franzina \cite[Theorem 3.1]{BF} obtained finite accumulation points for the $p$-energy on the unit $L^q$ sphere, $1<q<p$, on the union of two disjoint balls. Their construction uses the scaling of the relative amplitudes on different components. Here the two powers agree and the domain is connected. We use the two-dimensional eigenspace at the second frequency of a disk or square. The starting point is related to Bobkov's use of the splitting at a square. We work below $2$, where small disks have small $p$-capacity, and use a sequence of local changes in the domain at fixed $p$.

In the centrally odd subspace we assign moments $1,t$ close to the coordinates of the two linear modes and minimize $R$. At the minimizer $u$ we keep track of the remaining scalar multiplier $S$ and a constrained second variation $H$. A zero of $S$ gives an eigenfunction. We arrange simultaneous zeros of $S,H$ so that the construction can be iterated. We work only at finitely many prescribed $t$ at any one stage.

To see what a small disk can do, let $w$ minimize the quadratic form for a unit change in $t$. At a regular nodal point $P$ with $w(P)\ne0$, place a disk at a nearby center $C$ with $u(C)\simeq-rz w(P)$. At $t+rx$ the outer value there is approximately $r(x-z)w(P)$. The energy of suppressing that value is proportional to
\[
 \capP(B_h)\,r^p|w(P)|^p|x-z|^p.
\]
Choosing $h$ appropriately adds a positive multiple of $|x-z|^p$ to a rescaled quadratic polynomial. The resulting polynomial plus five such terms can have vanishing first and second derivatives at both $-1$ and $1$ and distinct values there. A degree argument realizes these prescriptions while preserving the other critical points.

Two issues are essential. The first is the cost of a disk in the quadratic form. Near the new disk the weight $|Du|^{p-2}$ of the linearization changes substantially. We use the inner profile of the \emph{new} minimizer to compute this cost. The second is loss of reflection symmetry across the nodal line. We prove inverse moment estimates that follow moving zeros, including near the boundary. This gives a fixed gain in the integrability of $Dw$ throughout the construction, even though the constants in the estimates may increase at each step.

Section~\ref{sec:scheme} states the local insertion result and gives the algebra of a split. Sections~\ref{sec:regular}--\ref{sec:form} develop the estimates for a finite configuration. Sections~\ref{sec:value}--\ref{sec:quadratic} prove the insertion result. Section~\ref{sec:initial} constructs the starting families. The degree argument and the passage to a common limiting domain occupy Sections~\ref{sec:degree} and~\ref{sec:limit}.

\section{Constrained coordinates and the local model}\label{sec:scheme}

Write $\delta=2-p>0$, $p'=p/(p-1)$, and take $p$ close to $2$. The outer domain $O$ will be a disk or a near-square rectangle centered at $0$. A finite domain $D$ is obtained by removing finitely many disjoint interior closed disks in antipodal pairs. It contains $0$. When applied to a function, $D$ denotes its gradient. Functions on smaller domains are extended by zero for comparison. All integrals without a measure are with respect to area unless otherwise indicated. Write $B_l(P)$ for the ball of radius $l$ centered at $P$ and $B_l=B_l(0)$ when the center is omitted or clear locally.

Let $\X,\Y$ be smooth compactly supported real functions in $O$ with the parities of the first and second coordinates, respectively. Their supports stay away from the holes and a reserved ball about $0$ for future insertions. Put $L_x(v)=\int\X v$, $L_y(v)=\int\Y v$. In
\[
 V(D)=\{v\in W^{1,p}_0(D):v(-P)=-v(P)\}
\]
minimize $R$ subject to $L_y(v)=1,\ L_x(v)=t$. Denote the minimizer by $u$ and put
\[
 \lambda=R(u),\qquad M=\int_D|u|^p,\qquad
 \E_\lambda(v)=\int_D(|Dv|^p-\lambda|v|^p).
\]
The choices ensuring existence and uniqueness are given in Sections~\ref{sec:form} and~\ref{sec:initial}. For
$\Z=V(D)\cap\ker L_x\cap\ker L_y$ we have $\E_\lambda'(u)[\Z]=0$. Testing also on $u$ gives
\begin{equation}\label{eq:S}
 \E_\lambda'(u)=S(L_x-tL_y)
\end{equation}
on all of $W^{1,p}_0(D)$, since both sides vanish on centrally even tests. In particular $S=0$ suffices for \eqref{eq:eig}.

Write
\[
 \rho=|Du|^{-\delta},\quad \mu=|u|^{-\delta},\quad
 A=\rho(I-\delta e\otimes e),\quad e=Du/|Du|.
\]
The zero sets in these formulas will have measure zero. Define
\begin{align}
 B_u(v,v')&=p\int_D A Dv\cdot Dv'-p(p-1)\lambda\int_D\mu vv',\label{eq:B}\\
 H&=B_u(w,w)=\min_{L_y(v)=0,\ L_x(v)=1} B_u(v,v).\label{eq:H}
\end{align}
The space for \eqref{eq:H} consists of centrally odd $v\in W^{1,2}_0(D)$ with $\int_D\rho|Dv|^2<\infty$. We use this full form domain. The multiplier and form minimum are defined without assuming smooth dependence of $u$ on $t$.

We shall use compact continuous families of finite configurations with finitely many marked values of $t$, called labels. Each has its own $u,w,\lambda,M,S,H$. In a fixed family the disks have positive radii, stay separated and vary continuously. All limits in a single insertion are uniform over the old family. At the origin require
\begin{equation}\label{eq:m}
 u_y(0)>0,\qquad m=-u_x(0)/u_y(0),\qquad (w_x+m w_y)(0)>0,
\end{equation}
and require distinct $m$ at different labels. The other conditions of admissibility are specified in Section~\ref{sec:form}.

\subsection{The insertion rule}
Select one label $t$ and finitely many distinct small positive abscissas $s_i$. On the nodal graph through $0$ take the points $P_i=(s_i,y_i)$ and put
\[
 a_i=u_y(P_i),\qquad b_i=w(P_i).
\]
By \eqref{eq:m} and oddness both numbers are positive for small $s_i$. At the other labels the functions are nonzero at $P_i$ by the distinct tangents. We can take disjoint regular neighborhoods of $\pm P_i$, avoiding $0$ and the old disks, where all vertical derivatives of the marked minimizers are positive. These choices are uniform by compactness.

Fix shifts $z_i\in\R$ and positive weights $k_i$ ranging in compact subintervals of $(0,\infty)$. For small $r>0$ set
\begin{equation}\label{eq:scales}
 \gamma=(\log(1/r))^{-4},\qquad R_0=r\gamma,\qquad
 \kappa=2\pi\left(\frac{\delta}{p-1}\right)^{p-1}.
\end{equation}
At the two centers $\pm C_i$ remove disks of radius $h_i$, where
\begin{equation}\label{eq:holes}
 C_i=P_i-(0,r b_i z_i/a_i),\qquad
 h_i=r\left(\frac{\gamma k_i}{2\kappa b_i^p}\right)^{1/\delta}.
\end{equation}
Stars denote quantities after this insertion. For the selected label the new labels have the form $t+rx$ for a fixed finite list of distinct $x$ avoiding the shifts. Define
\begin{equation}\label{eq:model}
 G(x)=\frac{S}{\gamma r}x+\frac{H}{2\gamma}x^2+\sum_i k_i|x-z_i|^p .
\end{equation}

\begin{prop}[Insertion]\label{prop:insert}
For an admissible family restrict the old parameters to any compact subsets, possibly depending on $r$, where $|S|\le C\gamma r$, $|H|\le C\gamma$ at the selected label. Then
\begin{equation}\label{eq:jets}
 \frac{M(\lambda_*-\lambda)}{\gamma r^2}=G(x)+o(1),\qquad
 \frac{S_*}{\gamma r}=G'(x)+o(1),\qquad
 \frac{H_*}{\gamma}=G''(x)+o(1).
\end{equation}
Also
\begin{equation}\label{eq:tangents}
 m_*=m-rx\frac{(w_x+m w_y)(0)}{u_y(0)}+o(r).
\end{equation}
At each other label keep the old $t$. There $\lambda_*,S_*,H_*,m_*$ tend to their old values. For all sufficiently small fixed $r$ the resulting families are admissible, provided all labels stay in the allowed range.
\end{prop}

\subsection{Algebra of two new labels}\label{sec:algebra}
The following calculation explains why the three separate estimates in \eqref{eq:jets} are useful.
\begin{lem}\label{lem:split}
There are five shifts $0,\pm a,\pm b$ in $(-1,1)$, positive coefficients $k_z$ and real $\sigma,\eta$ such that
\[
 g(x)=\sigma x+\tfrac12\eta x^2+\sum_z k_z |x-z|^p
\]
satisfies $g'(\pm1)=g''(\pm1)=0$ and $g(1)>g(-1)$. With $k_0,k_b,k_{-b}$ fixed, the affine map
\[
 (\sigma,\eta,k_a,k_{-a})\mapsto
 (g'(-1),g''(-1),g'(1),g''(1))
\]
is invertible.
\end{lem}
\begin{proof}
For a function $f$ smooth near the two endpoints put
\begin{align*}
 A_0(f)&=f''(1)+f''(-1)-f'(1)+f'(-1),\\
 B_0(f)&=f''(1)-f''(-1),\\
 C_0(f)&=f(1)-f(-1)-f'(1)-f'(-1).
\end{align*}
These annihilate polynomials of degree at most two. Vanishing of $A_0,B_0$ is exactly the condition for adding a linear and a quadratic term to cancel all four derivatives. Then $C_0$ gives the resulting value difference.

For $f_z=|x-z|^p$ the first functional is even in $z$, the others odd. We have $A_0(f_0)=2p(p-2)<0$. As $z\uparrow1$, both $A_0(f_z)$ and $B_0(f_z)$ tend to positive infinity, whereas $C_0(f_z)\to2^{p-1}(p-2)\ne0$. Choose $a,b$ near $1$ with positive $A_0,B_0$ and distinct ratios $C_0/B_0$. Start with equal coefficients within each opposite pair and balance $A_0$ by $k_0>0$. Vary the two pair differences while preserving the sums and keeping $B_0=0$. The distinct ratios allow $C_0>0$ with arbitrarily small changes. Finally the two columns for $a,-a$ have independent $(A_0,B_0)$ coordinates. These two functionals on the derivative data have common kernel spanned by the columns for $x,x^2/2$, proving invertibility.
\end{proof}

\section{Local estimates near the linear exponent}\label{sec:regular}

We record the uniformity in $p$ needed in the proof. A constant or exponent called absolute is valid after restricting $p$ to a fixed left neighborhood of $2$. The upper bounds on $\lambda$ used below can all be taken to be $30$. We write $\av{B}{f}=|B|^{-1}\int_B f$.

\subsection{Regularity and reflection}
\begin{lem}\label{lem:regular}
In a unit ball let
\[
 -\Div(b_1 |Dv|^{p-2}Dv)=f
\]
with $b_1$ positive Lipschitz. Bounds on its Lipschitz norm and reciprocal, on $\norm{v}_{W^{1,p}}$ and on $\norm f_8$ give an interior $W^{2,4}$ bound and hence a $C^{1,1/2}$ bound on smaller balls. The required smallness of $2-p$ is absolute.
\end{lem}
\begin{proof}
We follow the perturbative use of the Laplacian estimate in \cite{MRS}. We include details for the varying coefficients and data here. Regularize the flux by
\[
 b_1(\epsilon^2+|Dv|^2)^{-\delta/2}Dv+\tau Dv
\]
with $\epsilon,\tau>0$. Approximate $b_1,f$ smoothly with the stated bounds, and the Dirichlet extension $v$ by smooth functions converging in $W^{1,p}$, taking $\tau$ small enough that their extra quadratic energies tend to zero. Minimize the regularized convex functional with these boundary data. Comparison and Poincar\'e give uniform bounds on $\int |Dv|^p+\tau\int |Dv|^2$ for the regularized solutions, denoted here by the same letter. They converge strongly in $W^{1,p}$ to the given solution. Indeed the regularized $p$-integrand differs from $|Dv|^p/p$ by at most $C\epsilon^p$, and the quadratic term is nonnegative. Comparison with the approximated extension, weak lower semicontinuity and uniqueness give convergence of the energies and then strong convergence.

For fixed parameters the flux derivative is bounded and uniformly elliptic. Interior difference quotients give $W^{2,2}_{\rm loc}$, and the differentiated scalar equations give H\"older continuity of the first derivatives by the interior divergence-form estimate. The terms from differentiating the coefficient belong locally to every finite $L^q$ by planar Sobolev embedding. Linear regularity then justifies the following computation with smooth data. Dividing the equation by the scalar factor in the flux gives
\[
 |\Delta v|\le \delta |D^2v|+C |Dv|+C|f|(1+|Dv|^\delta).
\]
The last term is bounded in $L^4$ for $8\delta<p$. Apply the $L^4$ Calder\'on--Zygmund estimate to a cutoff times $v$ and absorb the second derivatives, choosing $\delta$ using only the Laplacian constant. For $1/2\le a<b<1$ interpolation on $B_b$,
$\norm{Dv}_4\le h\norm{D^2v}_4+C h^{-1}\norm v_4$, gives
\[
 \norm{D^2v}_{4,B_a}\le \theta\norm{D^2v}_{4,B_b}
       +C_\theta (b-a)^{-m}(1+\norm v_{4,B_1})
\]
for an absolute $m$ and arbitrarily small $\theta>0$. Iterating with geometrically decreasing gaps to an interior radius and $\theta<2^{-m}$ proves the estimate. The $L^4$ norm is controlled by Sobolev embedding. Pass to the limit in the regularization.
\end{proof}

We use odd reflection across straight zero edges, twice at right angles. Across a circle use odd reflection by inversion. If the length factor of inversion on the reflected side is $\ell$, take $b_1=\ell^{2-p}$ there and $1$ on the original side. The reflected source is minus the pullback times $\ell^2$. Changing variables in the integral identity gives the difference of two tests on the original side, with zero trace on the circle. Hence the reflected equation holds weakly. The factors are Lipschitz in a collar. Its width may depend on the particular circle.

\subsection{A doubling estimate at moving boundary zeros}
In the charts where the pinning densities vanish the reflected equation has the form
\begin{equation}\label{eq:local}
 -\Div(b_1 |Du|^{p-2}Du)= f=\lambda b_2|u|^{p-2}u,\qquad
 1/2\le b_1,b_2\le2 .
\end{equation}
Write $M_l(z)=\sup_{B_l(z)}|Du|$ and $D_0=2^{3/2}$. We suppress $z$ when the balls are concentric.

\begin{lem}\label{lem:doubling}
There are absolute positive $\epsilon_0,T_0$ with the following properties.
\begin{enumerate}
\item For the equation in Lemma~\ref{lem:regular}, on an interior ball $B_{2l}$ with $1/2\le b_1\le 2$, if $l\,\mathrm{Lip}(b_1)\le\epsilon_0$, then
\begin{equation}\label{eq:prop}
 l\norm{f}_{\infty,B_{2l}}\le\epsilon_0 M_l^{p-1},\quad
 M_l>D_0 M_{l/2}\quad\Longrightarrow\quad M_{2l}>D_0 M_l.
\end{equation}
\item Suppose \eqref{eq:local} holds through radius $4T$, with $T\le T_0$, $4T\,\mathrm{Lip}(b_1)\le\epsilon_0$, and
\begin{equation}\label{eq:top}
 0<M_l<D_0 M_{l/2}\qquad (T\le l\le 2T).
\end{equation}
Then for all $0<l<T$,
\begin{equation}\label{eq:ratio}
 0<M_l\le C M_{l/2},\qquad l\norm f_{\infty,B_l}\le C M_l^{p-1}
\end{equation}
with absolute $C$.
\end{enumerate}
\end{lem}
\begin{proof}
If the first assertion fails, take $\delta,\epsilon_0\to0$. Subtract the central value and rescale by $l$ in space and $lM_l$ in values. The gradients are bounded by $D_0$ on $B_2$. Lemma~\ref{lem:regular} and the weak equation give a $C^1_{\rm loc}$ limit which is harmonic. Its gradient has supremum one on $B_1$, at most $1/D_0$ on $B_{1/2}$ and at most $D_0$ on $B_2$. The complex derivative is holomorphic. Convexity of the log maximum in log radius forces equality throughout this three-circles inequality, using the one-sided limit at $2$. Equality would give a monomial of degree $3/2$. Indeed on any interior subannulus equality in the harmonic majorant for the log modulus forces the modulus to be a constant times $|z|^{3/2}$, impossible for a single-valued holomorphic function.

For the second assertion first suppose
$l\lambda |u(z)|^{p-1}\le c_0 M_l^{p-1}$ with $c_0$ sufficiently small. If $M_{2l}\le D_0M_l$, then $|u|\le |u(z)|+2lM_{2l}$ on $B_{2l}$ gives the source bound in \eqref{eq:prop} for small $T_0$. Consequently any ratio exceeding $D_0$ propagates upward. The condition on $u(z)$ persists since $D_0^{p-1}>2$. This contradicts \eqref{eq:top}. It also excludes vanishing of $M_l$ on a ball by considering the first positive dyadic scale above it, since then $u(z)=0$.

In the remaining case $lM_l\le C l^{p/(p-1)}|u(z)|$. Hence $f$ has fixed sign and absolute value comparable to $\lambda|u(z)|^{p-1}$ in $B_l$. A nonnegative rescaled bump in $B_{l/2}$ gives $M_{l/2}^{p-1}\ge c l\lambda|u(z)|^{p-1}$. This proves both estimates. In the first case the source estimate follows directly from the bound on $|u(z)|$ and the definition of $M_l$.
\end{proof}

There is a second useful situation for \eqref{eq:ratio}. On a compact interior patch where $b_1=1$ and $f$ has one sign with $0<f_0\le |f|\le 2 f_0$, it holds for sufficiently small radii, with the same type of absolute constant. In fact the bump test gives $M_l\ge c(f_0l)^{1/(p-1)}$. If $M_l\le C_1(f_0l)^{1/(p-1)}$ use this lower bound at $l/2$. Otherwise $C_1$ can be chosen to start \eqref{eq:prop}. A ratio exceeding $D_0$ would propagate to a fixed radius in the patch and contradict the gradient bound for all sufficiently small $l$, since $D_0>2^{1/(p-1)}$. The threshold radius is allowed to depend on $f_0$ and the patch.

\begin{lem}\label{lem:inversepatch}
Suppose $1/2\le b_1\le2$ and \eqref{eq:ratio} holds with the absolute constants above for all centers and all sufficiently small radii on a patch. On smaller patches there is an absolute $\xi>0$ such that both $|Du|^{-\xi}$ and $|u|^{-\xi}$ are locally integrable. For every sufficiently small ball centered there,
\begin{equation}\label{eq:RH}
 \left(\av{B}{\rho^4}\right)^{1/4}\le C\essinf_B\rho ,
 \qquad \rho=|Du|^{-\delta},
\end{equation}
with absolute $C$. The integral bounds are uniform if the starting radii have a common positive lower bound and the gradient suprema there are bounded below.
\end{lem}
\begin{proof}
Restrict the starting radii so that $l\,\mathrm{Lip}(b_1)\le\epsilon_0$ and rescale on $B_l$ as in Lemma~\ref{lem:doubling}. By \eqref{eq:ratio} the rescaled source is bounded and somewhere in the half-ball the rescaled gradient has size bounded below. Lemma~\ref{lem:regular} gives a ball of fixed relative radius where a directional derivative has absolute value at least $c M_l$. On a smaller such ball also $|u|\ge c l M_l$, by variation in that direction and the gradient bound.

Pass to squares by inscribed and circumscribed balls and \eqref{eq:ratio}. At a fixed dyadic subdivision depth there is at least one subsquare satisfying both lower bounds relative to the parent side and gradient supremum. Every subsquare at that depth has supremum at least a fixed fraction of the parent's by a bounded number of concentric enlargements about its center. Repeat on the unselected cells. After $k$ steps the remaining fraction is at most $(1-c)^k$, and on cells selected at this step the two bounds are at least $c c_1^k$ times the starting supremum and its product with the starting length, respectively, with absolute $0<c_1<1$. Summing gives the inverse moments, in particular $\av{B}{(M_l/|Du|)^\xi}\le C$ for $B=B_l$. This implies \eqref{eq:RH} for $4\delta\le\xi$.
\end{proof}

For a reflected boundary patch we obtain \eqref{eq:RH} on $B\cap D$ by the fixed lower area fraction for balls centered in $\overline D$ at sufficiently small scales. Where $Du\ne0$, the same estimate follows by continuity at small scales, and negative powers of $|u|$ of order less than one are integrable by integration in a coordinate direction.

\subsection{An estimate independent of the inner radius}
A second inverse estimate will be used \emph{during} insertion, when a disk shrinks to a point. Here a lower bound for the function is available but the lower bound on its source deteriorates.

\begin{lem}\label{lem:flux}
Let $0<\epsilon<1/2$, $0<l<1$ and $A_\epsilon=\{\epsilon<|\zeta|<1\}$. Suppose $V$ solves
\[
 -\Delta_p V=\lambda l^p V^{p-1}=f,\quad
 V\ge c(|\zeta|-\epsilon),\quad
 \norm V_{W^{1,p}(A_\epsilon)}\le C_1,
 \qquad 0<c_1\le\lambda\le30 .
\]
For an absolute $\sigma>0$, writing $J=|DV|^{p-2}DV$ and $d$ for distance to the two circles, we have
\begin{equation}\label{eq:flux}
 \int_{A_\epsilon}d^6|J|^{-\sigma}\le C l^{-2p},
\end{equation}
with $C$ independent of $l,\epsilon$ for fixed $c,c_1,C_1$.
\end{lem}
\begin{proof}
We use $J\in W^{1,2}_{\rm loc}$, the local flux regularity of \cite[Theorem 2.1]{CM}. Here the right side is locally bounded by Lemma~\ref{lem:regular} and local Sobolev embedding. We give the short near-linear argument as well. For the regularization in Lemma~\ref{lem:regular} with $b_1=1$, the derivative of the flux with respect to the gradient is a scalar times the identity plus a relative error at most $\delta$. By symmetry of the Hessian the regularized flux satisfies $|\curl J|\le C\delta |DJ|$. Its $L^2$ norm is bounded by the regularized energy bounds. Apply
\[
 \int |DW|^2=\int (|\Div W|^2+|\curl W|^2)
\]
to the flux times an interior cutoff and absorb the curl term. This gives the asserted regularity on taking weak limits. The curl estimate for the limit follows directly off $DV=0$, and $DJ=0$ almost everywhere on $\{J=0\}$.

Set $T=(s+|J|^2)^{-\sigma/2}$, $s>0$. Since $|J||DT|\le\sigma T |DJ|$, the same identity applied to $\phi J T^{1/2}$ and absorption for small $\delta,\sigma$ give
\[
 \int\phi^2 T |DJ|^2\le C\int\phi^2 T f^2+
 C\int |D\phi|^2 |J|^{2-\sigma}
\]
for compactly supported Lipschitz $0\le\phi\le1$. In the test $\phi^2 f T$ for $-\Div J=f$, the term involving $DT$ is bounded by
$\sigma(\int\phi^2 T f^2)^{1/2}(\int\phi^2 T |DJ|^2)^{1/2}$.
Thus
\[
 \int\phi^2 T f^2\le C\int |D\phi|^2|J|^{2-\sigma}
  +C\int (|D\phi| f+\phi^2|Df|)|J|^{1-\sigma}.
\]
The tests are legitimate by local $W^{1,2}$ regularity of $J$ and local positivity of $V$. Take $\phi=(d-s')_+^2$. Then $\phi^2|Df|\le C |DV|$. The right side is bounded independently of $s,s',l,\epsilon$ by H\"older and $1+(p-1)(1-\sigma)\le p$. Let $s,s'\downarrow0$ and use $d^4 f^2\ge c' l^{2p}d^6$.
\end{proof}

\section{Finite configurations and the quadratic form}\label{sec:form}

\subsection{Gaps and coercivity}
For the disk and rectangles $(-s,s)\times(-1,1)$ with $s$ sufficiently close to one, write $L_0$ for integration against the positive normalized linear ground state. The next two linear modes $X_O,Y_O$, normalized in $L^2$, have the parities of $x,y$. Their eigenvalues are close to the common value at the disk or square, respectively, and the fourth is separated from both. The first two centrally odd modes are exactly $X_O,Y_O$. Use smooth approximations $\X,\Y$ close in $L^2$ with the stated parities and
\[
 L_x(X_O)=L_y(Y_O)=1 .
\]
Choose smooth dual tests of the corresponding parities supported on the density supports, for example scalar multiples of the densities. All holes will lie in small neighborhoods disjoint from these supports. We also use a centrally even test, supported away from the holes, with $L_0=1$.

Put $\Z_0=\ker L_0\cap\ker L_x\cap\ker L_y$ in the full space $W^{1,p}_0(D)$. It contains $\Z$. The following constants can be chosen before the iteration.
\begin{lem}\label{lem:gap}
For densities sufficiently close to the modes, $s$ near one in the rectangular case, $|t|\le t_0$ small, and $p$ sufficiently close to $2$, there are constants $L<30$ and $\theta<1$ such that
\begin{equation}\label{eq:gap}
 L\norm z_p^p\le \theta\norm{Dz}_p^p\qquad (z\in\Z_0).
\end{equation}
Here $L$ can be taken strictly above both mode eigenvalues. For holes confined to sufficiently small balls about a fixed finite set of points, the pinned minima exist and are strictly below $L$. The gradient norm and mass are bounded above and the mass is bounded away from zero uniformly for every competitor of quotient at most $L$ with $L_0=0,L_y=1,L_x=t$.
\end{lem}
\begin{proof}
Use the gap to the fourth eigenvalue, choosing $L$ between the common second eigenvalue and the fourth at the reference outer domain. To see stability, extend by zero to a fixed larger ball and let $p\uparrow2$, the densities approach the modes and the outer domains approach the reference domain. For $\norm{Dz}_p=1$ pass to weak limits in every fixed $W^{1,a}$, $1<a<2$, using compactness in each fixed finite $L^q$ by taking $a$ close enough to $2$. H\"older and then $a\uparrow2$ give $\norm{Dz_\infty}_2\le1$. The limit has zero trace on the outer domain and is orthogonal to its first three modes. This proves \eqref{eq:gap} with slack.

For upper tests cut the two modes off on the prescribed balls by logarithmic cutoffs equal to one outside the concentric balls of square-root radius. The squared gradient costs tend to zero, and H\"older gives the comparison for $p$ near $2$. The two by two moment matrix approaches the identity, so suitable combinations give the required bound for small $|t|$. The neighborhoods and density supports are chosen together, as detailed in Section~\ref{sec:initial}. If the competitor norms were unbounded, normalization by the gradient norm would give vanishing moments. Subtract the two odd dual tests times those moments and use \eqref{eq:gap} for a contradiction. The lower mass bound follows from $L_y=1$. The direct method now gives the minima.
\end{proof}

For vectors or scalars let $P(a)=|a|^p$ and
$D_P(a,b)=P(a+b)-P(a)-P'(a)b$. We use
\begin{equation}\label{eq:convex}
 \frac{p(p-1)}{2}\frac{|b|^2}{(|a|+|b|)^\delta}
 \le D_P(a,b)\le C_p |a|^{-\delta}|b|^2,\qquad C_p\to1\quad(p\uparrow2).
\end{equation}
The lower estimate follows by integration of the Hessian. For the upper one normalize $|a|=1$. On compact annuli in $b$ the ratio to $|b|^2$ tends uniformly to one, near zero use the Hessian, and for large $b$ use $|b|^{p-2}\le1$ and the triangle inequality. Also $D_P(a,b)\le C|b|^p$ by H\"older continuity of $P'$. On any measurable set $F$ the integrated lower estimate is
\begin{equation}\label{eq:holder}
 \int_F D_P(a,b)\ge\frac{p(p-1)}2
 \frac{\norm b_{p,F}^2}{(\norm a_{p,F}+\norm b_{p,F})^\delta}
\end{equation}
by H\"older.

We maintain the weighted gap, with $\theta<1$ enlarged if necessary,
\begin{equation}\label{eq:wgap}
 \sup_{0\ne z\in\Z_0}
 \frac{\lambda\int_D\mu z^2}{\norm{Dz}_p^2}<\theta .
\end{equation}
The initial strict inequality will follow by the argument of Lemma~\ref{lem:gap} with $\mu$ tending to one on the domain as $p\uparrow2$. In passing to a smaller domain it persists if the change in $\lambda\mu$ there is small in $L^2$, by zero extension and Sobolev embedding. The slack is uniform on a compact finite family by transport of domains and the moment corrections. One can equivalently budget a summable series of increases in this bound.

Suppose a pinned stationary function $u$ has quotient at most $L$ and satisfies \eqref{eq:wgap}. Equations \eqref{eq:S}, \eqref{eq:convex} and \eqref{eq:holder} imply
\begin{equation}\label{eq:coercive}
 \E_\lambda(u+z)\ge c\norm{Dz}_p^2 \quad(z\in\Z_0)
\end{equation}
for competitors within the bounds of Lemma~\ref{lem:gap} with a fixed enlargement. Indeed the coefficient is at least
$p(p-1)/(2(\norm{Du}_p+\norm{Dz}_p)^\delta)-C_p\theta$, positive uniformly for $p$ sufficiently close to $2$. This proves minimality and uniqueness and also applies to competitors without central oddness. In particular it suffices to prove \eqref{eq:wgap} for one minimizer on a new domain.

\subsection{Admissibility}
The numbers $S$ are bounded by testing \eqref{eq:S} on the dual test for $L_x$. The source in the equation for $u$ is
\begin{equation}\label{eq:source}
 \lambda |u|^{p-2}u+(S/p)(\X-t\Y).
\end{equation}
It is bounded in $L^8$ by Sobolev embedding for $p$ near $2$. Lemma~\ref{lem:regular} and reflection give $C^{1,1/2}$ bounds up to the boundary on each fixed finite family.

\begin{defn}\label{def:adm}
In addition to the geometric, moment and quotient conditions above, an admissible finite family has, at each label, the gap \eqref{eq:wgap} and the following properties.
\begin{enumerate}
\item A finite collection of patches covers the possible boundary zeros of $Du$, including any corners. Each patch is free of the pinning sources on an enlarged neighborhood. On reflection \eqref{eq:local} holds, with \eqref{eq:top} and the smallness conditions of Lemma~\ref{lem:doubling} for a top scale $T$ and all centers in the patch. These conditions hold on slightly larger patches with strict margins.
\item Outside these patches $Du$ is nonzero at all boundary points and at every interior zero of $u$. It is nonzero on the supports of the two densities.
\item Condition \eqref{eq:m} holds and the tangents at distinct labels are distinct.
\end{enumerate}
\end{defn}

We verify below that $w$ is well defined using just the first two conditions and the gap. Compactness of parameters always refers to finite configurations with continuous densities, domains and labels. Under smooth identifications of domains, $u$ varies continuously in $W^{1,p}$ by variational comparison, uniqueness and convergence of the energies. For the upper comparison correct the transported moments by the two dual tests. For the lower one use the uniform bound and weak compactness. The local estimates upgrade the convergence to $C^1$ by compactness. Identifications can be chosen locally by moving finitely many disjoint boundary collars, respecting central symmetry. For a varying rectangle change the outer edges far from the holes.

It follows from Section~\ref{sec:regular} that
\begin{equation}\label{eq:inverse}
 \int_D (|u|^{-\xi}+|Du|^{-\xi})\le C_\familyc,\qquad
 \left(\av{B\cap D}{\rho^4}\right)^{1/4}\le C\essinf_{B\cap D}\rho
\end{equation}
for an absolute $\xi>0$, the latter on sufficiently small balls centered in $\overline D$. Indeed use Lemma~\ref{lem:inversepatch} on the reflected patches. At any other critical point the function is nonzero and the pinning densities vanish nearby, so the interior fixed-sign argument following Lemma~\ref{lem:doubling} applies. At noncritical points use continuity and integration in a coordinate direction. Compactness in space and parameter gives the bounds, also for sequences converging in $C^1$ on the given charts with the same local equations. The radius threshold can depend on the family. We will reduce $\xi$ by an absolute amount if needed in Section~\ref{sec:newweights}.

\subsection{The form minimizer}
H\"older gives
\begin{equation}\label{eq:weighted}
 \norm{Dz}_{p,F}^2\le
 \left(\int_F |Du|^p\right)^{\delta/p}\int_F\rho|Dz|^2 .
\end{equation}
Since $A\ge(p-1)\rho I$, the form $B_u$ on $\Z$ is coercive relative to the weighted gradient norm by \eqref{eq:wgap}. Here and below the factors involving bounded energies to powers $O(\delta)$ are absorbed using the fixed slack in $\theta$. On a finite family $\rho$ is bounded below by a positive constant. The form domain is Hilbert for the weighted gradient norm, since a Cauchy sequence has an unweighted Sobolev limit and the weighted gradients converge to its gradient. Smooth tests have finite norm by \eqref{eq:inverse}. Subtracting the fixed dual test and using coercivity gives existence and uniqueness in \eqref{eq:H}, with bounded weighted gradient norm. The equation for $w$ in the full form domain is
\begin{equation}\label{eq:lin}
 \int_D A Dw\cdot Dv=\int_D g v,\qquad
 g=\lambda(p-1)\mu w+\alpha\X+\beta\Y .
\end{equation}
Use stationarity on $\Z$ and central symmetry. Testing on the dual tests bounds the two multipliers. In particular $\norm g_4\le C_\familyc$ by \eqref{eq:inverse} and Sobolev embedding.

\begin{lem}\label{lem:gain}
There is an absolute $\eta_0>0$ such that on every fixed finite family
\[
 \norm{Dw}_{2+\eta_0}\le C_\familyc .
\]
\end{lem}
\begin{proof}
Set $U=\sqrt\rho\,|Dw|$ in $D$ and zero outside. Use $\chi^2(w-k)$ in \eqref{eq:lin} for a cutoff on a ball $B$ of radius $l$, with $k$ the mean on an interior ball, zero for a ball centered on the boundary. The test belongs to the form domain by \eqref{eq:inverse}. The boundary case uses the zero extension of $w$ and a fixed exterior area fraction on sufficiently small balls. Cauchy's inequality gives
\begin{align*}
 \av{B/2}{U^2}
 &\le C l^{-2}\av{B\cap D}{\rho|w-k|^2}
       + C\av{B\cap D}{|g||w-k|}\\
 &\le C\left(\av B{U^{3/2}}\right)^{4/3}+C_\familyc .
\end{align*}
Indeed $(\av B{|w-k|^4})^{1/4}\le C l(\av B{|Dw|^{3/2}})^{2/3}$ by Sobolev--Poincar\'e. Use \eqref{eq:inverse} to cancel the factor $\essinf\rho$ in the first term. For the second use Young's inequality and boundedness of $l^2(\av{B\cap D}{|g|^2})/\essinf_{B\cap D}\rho$. Enlargement about a boundary point handles balls meeting the boundary, with a fixed dilation.

For precision we give the self-improvement argument. With $K\ge1$ sufficiently large depending on the family, $F=(U+K)^{3/2}$ satisfies
\[
 \av B{F^q}\le C(\av{a B} F)^q,\qquad q=4/3,
\]
on all sufficiently small balls, with absolute $a,C$. For $t\ge t_0$ sufficiently large, averages of $F$ on every ball above the allowed radius are below $t$, since $F-K^{3/2}$ is integrable and compactly supported. At each Lebesgue point with $F>t$ take the largest radius with average $t$. We can take $t_0$ large enough that fivefold enlargements are still allowed. Select disjoint such balls whose fivefold enlargements cover the points. The displayed inequality on the enlargements bounds their $F^q$ integrals by $C t^q$ times the original areas. On each original ball the integral of $F$ over $\{F>t/2\}$ is at least $t|B|/2$. Thus
\[
 \int_{F>t}F^q\le C t^{q-1}\int_{F>t/2}F.
\]
Multiply by $\epsilon t^{\epsilon-1}$ and integrate from $t_0$ to $N$. The left is $\int_{F>t_0}F^q(\min(F,N)^\epsilon-t_0^\epsilon)$. The right is bounded by $C'\epsilon\int_{F>t_0/2}F^q\min(F,N)^\epsilon$ for $0<\epsilon<1$, with $C'$ absolute. Take $t_0>2K^{3/2}$, absorb and let $N\to\infty$. This proves the claim since $\rho$ is bounded below on the family.
\end{proof}

Fix a large finite $q$ with $3/q+2/(2+\eta_0)<1$. Choose $\delta$ small enough that $\rho,\mu$ are bounded in $L^{4q}$ on each family by \eqref{eq:inverse}, $\delta q<p$, and for some $\nu\in(0,1)$
\begin{equation}\label{eq:margin}
\begin{aligned}
 &\norm{|Du|^{-\delta-\nu}|Dw|^{1+\nu}}_{p'}
 +\norm{|Du|^{-\delta-\nu}|Dw|^{2+\nu}}_1\\
 &\qquad+\norm{|Du|^{-\delta-\nu}|Dw|}_{p/(p-1-\nu)}
 +\norm{|u|^{-\delta-\nu}}_4\le C_\familyc .
\end{aligned}
\end{equation}
These follow from Lemma~\ref{lem:gain} and H\"older, using the absolute exponent in \eqref{eq:inverse}. We also take $W^{1,p}_0\hookrightarrow L^{12}$ by zero extension. In particular $A Dw\in L^{p'}$, so \eqref{eq:lin} extends to every $v\in W^{1,p}_0(D)$ by ordinary smooth density and
\begin{equation}\label{eq:orth}
 B_u(w,z)=0\qquad (z\in\Z)
\end{equation}
in this extended sense. At $S=H=0$ the critical point is degenerate in the following precise sense. The form annihilates $w$ against all tests in its domain. Indeed \eqref{eq:orth} handles the moment kernel, $B_u(w,w)=0$, and homogeneity gives
\[
 B_u(w,u)=(p-1)\E_\lambda'(u)[w]=0 .
\]
The moment vectors of $u,w$ span $\R^2$, and centrally even tests give zero by symmetry. In particular the null direction $w$ is independent of the scaling direction $u$.

The form minimum and its minimizer are continuous over the finite family. Indeed after identification the gradient matrices and mass weights converge in $L^q$ by \eqref{eq:inverse} and $C^1$ convergence of $u$. For the upper comparison transport $w$ and correct the moments. For the lower one use weak compactness in $W^{1,2+\eta_0}$ from Lemma~\ref{lem:gain}, hence uniform convergence along a subsequence. Replacing the moving coefficients by the limit costs $o(1)$ by H\"older. Lower semicontinuity for the fixed positive gradient term follows by truncation of its weight. Uniqueness identifies the limit. Near a regular nodal point the matrix $A$ is uniformly elliptic and H\"older continuous. The interior linear divergence-form Schauder estimate gives a local $C^{1,\alpha}$ bound for $w$, hence continuity in $C^1$ on smaller neighborhoods. Here the $L^4$ source is locally the divergence of a H\"older field by solving a Poisson equation and using $W^{2,4}$ regularity. This justifies all the local evaluations in Section~\ref{sec:scheme}.

\section{The minimum and the multiplier after insertion}\label{sec:value}

Fix a family as in Proposition~\ref{prop:insert}. All constants in this section may depend on the old family and on the fixed insertion data. In particular, $b_i$ may be very small, but is bounded below in this step. We use zero extensions from $D_*$ to $D$. Write
\[
 d=rx,\qquad U=u+dw,\qquad v=U+z,\quad z\in\Z,
 \qquad J_F(z)=\int_F D_P(DU,Dz),\quad J=J_D.
\]
Here $v$ has the new moments. Let $\B$ be the union of the balls of radius $R_0$ in \eqref{eq:scales} about the new centers. Put $A_i=b_i(x-z_i)$. On the ball about $C_i$ we have
\begin{equation}\label{eq:outervalue}
 U=r(A_i+o(1)),\qquad |DU|\le C
\end{equation}
by \eqref{eq:holes}, the local regularity and $R_0=o(r)$. At $-C_i$ replace $A_i$ by $-A_i$. In particular $|A_i|$ is bounded away from zero.

\subsection{Expansion on the old domain}
Using only the old weights, we obtain
\begin{align}
 \E_\lambda(v)&=Sd+\tfrac12 Hd^2+J(z)-\lambda\int_D D_P(U,z)
        +O(r^{2+\nu}+r^{1+\nu}\norm{Dz}_p),\label{eq:exp}\\
 \int_D D_P(U,z)&=\tfrac12 p(p-1)\int_D\mu z^2
        +O((r+\norm{Dz}_p)^{2+\nu}).\label{eq:mass}
\end{align}
Indeed, for $a\ne0$ the errors in the second order expansion of $P(a+b)$ and first order expansion of $P'(a+b)$ are bounded by
\[
 C |a|^{-\delta-\nu}|b|^{2+\nu},\qquad
 C |a|^{-\delta-\nu}|b|^{1+\nu},
\]
respectively. Use smooth Taylor estimates for $|b|<|a|/2$ and homogeneity for the complement. Expand $\E_\lambda(U)$ and $\E_\lambda'(U)[z]$ at $u$ with \eqref{eq:margin}. The mixed term vanishes by \eqref{eq:orth} and the only linear term is $Sd$. For \eqref{eq:mass} expand all three scalar terms defining $D_P(U,z)$ at $u$, using Sobolev embedding. In particular no information about the zero set of $U$ enters these estimates.

\subsection{Upper comparison and concentration}
The radial cutoff equal to zero through radius $h$ and one from $R_0$ on is chosen on the intervening annulus as
\begin{equation}\label{eq:cut}
 \chi(l)=\frac{1-(h/l)^\tau}{1-(h/R_0)^\tau},\qquad \tau=\frac{\delta}{p-1}.
\end{equation}
Its energy is $\kappa h^\delta(1-(h/R_0)^\tau)^{1-p}$ by integration. In particular, for any Sobolev function $f$ on this annulus,
\begin{equation}\label{eq:cap}
 \int_{B_{R_0}\setminus B_h}|Df|^p
 \ge \kappa h^\delta(1-(h/R_0)^\tau)^{1-p}
       |\langle f\rangle_{R_0}-\langle f\rangle_h|^p ,
\end{equation}
where brackets are circular means. Use Jensen on circles and H\"older with radial integral $\int_h^{R_0}l^{-1/(p-1)}\,dl$. Circular means are taken in their continuous representatives on compact radial intervals.

Use $U$ multiplied by the cutoffs \eqref{eq:cut} about all new centers. This preserves the moments exactly. In each ball the term $U D\chi$ has $p$-energy $\kappa h_i^\delta r^p(|A_i|^p+o(1))$ by \eqref{eq:outervalue}, since $h_i/R_0\to0$. The terms with $DU$ have $p$-energy $O(R_0^2)=o(\gamma r^2)$. By H\"older the same leading coefficient holds for the contribution to $J$, and $\norm{Dz}_p=O((\gamma r^2)^{1/p})=O(r)$. Set
\[
 Q=Sd+\tfrac12 Hd^2,\qquad
 T_r=2\sum_i\kappa h_i^\delta r^p |A_i|^p .
\]
Both are $O(\gamma r^2)$. The test has mass $M+O(r)$. Using \eqref{eq:exp} and the nonnegativity of $D_P(U,z)$ gives
\begin{equation}\label{eq:upper}
 M(\lambda_*-\lambda)\le Q+T_r+o(\gamma r^2).
\end{equation}

Take now any new pinned minimizer $v$. We have
\begin{equation}\label{eq:smallz}
 \norm{Dz}_p=O(r\sqrt\gamma),\qquad J(z)=O(\gamma r^2).
\end{equation}
First expand at $u$ using \eqref{eq:convex}--\eqref{eq:wgap}. The gradient remainder controls $\norm{dDw+Dz}_p^2$ by \eqref{eq:holder} with coefficient arbitrarily close to one under our initial choices, since all minimizers have bounded gradient norms. For the mass remainder bound $\int\mu(dw+z)^2$ by $(1+\epsilon)\int\mu z^2+C_\epsilon d^2\int\mu w^2$. Using the squared triangle inequality with small slack also for the gradients gives
$\E_\lambda(v)\ge Sd+c\norm{Dz}_p^2-Cr^2$.
By \eqref{eq:upper} and bounded mass this gives $\norm{Dz}_p=O(r)$ and hence mass $M+O(r)$. Now \eqref{eq:exp}, \eqref{eq:mass}, \eqref{eq:wgap} and \eqref{eq:holder} give
\[
 \E_\lambda(v)\ge Q+(1-\theta')J(z)-O(r^{2+\nu})
\]
for some $\theta'<1$. Here $\norm{DU}_p\le\norm{Du}_p+O_\familyc(r)$, so the same fixed slack applies. This and \eqref{eq:upper} prove \eqref{eq:smallz} and $|\lambda_*-\lambda|=O(\gamma r^2)$.

For the sharp bound we need the entire inner energy. In fact
\begin{equation}\label{eq:exterior}
 \tfrac12\lambda p(p-1)\int_D\mu z^2
 \le \theta'' J_{D\setminus\B}(z)+o(\gamma r^2)
 \qquad(\theta''<1).
\end{equation}
To prove it, along any sequence pass to limiting old parameters. Divide $z$ by $r\sqrt\gamma$ and use \eqref{eq:smallz} to take a weak $W^{1,p}$ and strong $L^4$ limit by zero extension. The limit lies in $\Z$ of the limiting old domain by the zero trace characterization there. Its gradient is also the weak limit of the normalized gradients restricted to $D\setminus\B$, since tests in $L^{p'}$ have vanishing norm on $\B$. The normalized masses converge by \eqref{eq:inverse} and continuity of the old functions, with the weights extended by zero outside their domains. Apply \eqref{eq:wgap} to the limit and weak lower semicontinuity to the exterior gradients in \eqref{eq:holder}. The denominator there can be bounded above by $(\norm{Du}_p+o(1))^\delta$ with the same slack. This gives \eqref{eq:exterior} by contradiction if its positive excess divided by $\gamma r^2$ remained bounded away from zero.

\subsection{No loss across the outer annuli}
We detail the role of the logarithm in \eqref{eq:scales}. In a fixed small chart about $C_i$ and on any measurable subset $F$,
\begin{equation}\label{eq:localenergy}
 \int_F(|Dz|^p+|Dv|^p)\le C(|F|+J(z)).
\end{equation}
This follows from $|b|^p\le C(D_P(a,b)+|a|^p)$ and bounded $DU$. For some circle of radius in a fixed interval $[l_0,2l_0]$ in this chart the mean of $z$ is $O(r\sqrt\gamma)$ by \eqref{eq:smallz}. Its change down to any radius in $[R_0,l_0]$ is bounded in absolute value by
\[
 C J(z)^{1/2}\left(\int_{R_0<l<2l_0}
               \frac{(|DU|+|Dz|)^\delta}{l^2}\dd\right)^{1/2},
 \qquad l=|\,\cdot-C_i|.
\]
Indeed integrate the radial derivative of the mean and use Cauchy--Schwarz and \eqref{eq:convex}. By \eqref{eq:localenergy} and H\"older on each dyadic annulus the integral is at most
\begin{equation}\label{eq:resistance}
 C_p\left(\log(1/R_0)+(\gamma r^2/R_0^2)^{\delta/p}\right)
\end{equation}
up to a family constant. Its product with $\gamma$ tends to zero. Thus uniformly
\begin{equation}\label{eq:means}
 \langle z\rangle_l=o(r)\quad(R_0\le l\le l_0),
 \qquad \langle v\rangle_{R_0}=r(A_i+o(1)).
\end{equation}

On $\B$ the integral $J_\B(z)$ differs from $\int_\B |Dv|^p$ by $o(\gamma r^2)$ by \eqref{eq:localenergy}, boundedness of $DU$ and $|\B|=o(\gamma r^2)$. Apply \eqref{eq:cap} to $v$ using the zero inner trace and \eqref{eq:means}. Summing, \eqref{eq:exp}, \eqref{eq:mass} and \eqref{eq:exterior} give the matching lower bound in \eqref{eq:upper}. Hence the first estimate in \eqref{eq:jets} follows from
$2\kappa h_i^\delta r^p b_i^p=\gamma r^2 k_i$. Equality must hold to leading order in each ball separately, so
\begin{equation}\label{eq:sharp}
 \int_{B_{R_0}(C_i)}|Dv|^p=\kappa h_i^\delta r^p(|A_i|^p+o(1)).
\end{equation}
All statements about $C_i$ also apply at the opposite center by oddness.

\begin{lem}\label{lem:profile}
On compact subannuli of $1<|\zeta|<\infty$,
\[
 v(C_i+h_i\zeta)/r=A_i\Phi(\zeta)+o(1)\quad\text{in } C^1,\qquad
 \Phi(\zeta)=1-|\zeta|^{-\delta/(p-1)} .
\]
\end{lem}
\begin{proof}
Pass to a subsequence with convergent data. By \eqref{eq:sharp} the rescaled functions have gradient $p$-energy $\kappa |A_i|^p+o(1)$ out to $R_0/h_i\to\infty$. They vanish on the unit disk. Local weak limits have at most this energy. Their means tend to the limiting $A_i$ at infinity, since \eqref{eq:cap} from any fixed $L>1$ to $R_0/h_i$ bounds the mean difference by $C L^{-\delta/p}$ and fixed trace integrals pass to the limit. Applying \eqref{eq:cap} on the exterior to the limit gives the reverse bound. Equality gives the unique radial profile by strict convexity and \eqref{eq:cut}. The rescaled equation has source $\lambda_* h_i^p |v_{\rm sc}|^{p-2}v_{\rm sc}$ in terms of the rescaled function $v_{\rm sc}$. The local energy and the zero inner values give local $W^{1,p}$ bounds and thus $L^8$ bounds on this source. Lemma~\ref{lem:regular} yields $C^1$ convergence on the indicated subannuli.
\end{proof}

\subsection{The multiplier}
Fix $1<l_1<L<\infty$ and take $\psi=0$ through radius $l_1$, $\psi=1$ from $L$ on, with
\[
 \psi(\zeta)=\frac{\Phi(\zeta)-\Phi(l_1)}{\Phi(L)-\Phi(l_1)}
 \qquad (l_1<|\zeta|<L).
\]
Use $w$ multiplied by $\psi((\,\cdot-C_i)/h_i)$ near each center, including antipodes. Denote the resulting function by $w+q_0$, so that the moments are unchanged. Testing \eqref{eq:S} on the new domain and then using old domain integrals gives
\[
 S_*=\E_\lambda'(v)[w]+\E_\lambda'(v)[q_0]+O(\gamma r^2)
\]
by the value estimate and bounded $L^p$ norms of the tests. By the Taylor estimate before \eqref{eq:mass} and \eqref{eq:orth},
\[
 \E_\lambda'(v)[w]=S+B_u(w,dw+z)+O(r^{1+\nu})
                 = S+Hd+o(\gamma r).
\]
For the gradient error use the third norm in \eqref{eq:margin} against $|D(v-u)|^{1+\nu}$, and for the scalar error use the last norm there and Sobolev embedding.

The mass term involving $q_0$ is $O_L(h_i^{2/p})=o(\gamma r)$ per disk by H\"older. The gradient term containing $(\psi-1)Dw$ is $O_L((\gamma r^2)^{1-1/p}h_i^{2/p})=o(\gamma r)$ by \eqref{eq:sharp}. For the term containing the derivative of the cutoff, Lemma~\ref{lem:profile} gives at $C_i$
\[
 p r^{p-1}h_i^\delta b_i |A_i|^{p-2}A_i
 \int_{l_1<|\zeta|<L}|D\Phi|^{p-2}D\Phi\cdot D\psi
 +o(\gamma r).
\]
The integral equals $\kappa$ by constant radial flux. The antipodal contribution is identical. Substitution of \eqref{eq:holes} proves the second formula of \eqref{eq:jets}.

\subsection{Perturbation at the other labels}
At each unselected label use its own $u,v$ for the old and new minimizers and set $U=u$, $z=v-u$. A cutoff of $u$ between radii $h_i$ and $2h_i$ at every new center gives an upper cost $O(r^\delta)$ since $u,Du$ are bounded there. By inclusion, \eqref{eq:coercive} and \eqref{eq:convex},
\begin{equation}\label{eq:remote}
 0\le\lambda_*-\lambda\le C r^\delta,\qquad
 \norm{Dz}_p=O(r^{\delta/2}),\qquad J(z)=O(r^\delta).
\end{equation}
For the last bound use $\E_\lambda'(u)[z]=0$ and estimate the scalar remainder by \eqref{eq:wgap}. The fixed dual test gives $S_*\to S$. At every label \eqref{eq:smallz} or \eqref{eq:remote} and Lemma~\ref{lem:regular} give $C^1$ convergence on compact charts away from the limiting insertion points, including old boundary charts. All these conclusions hold for any choice of new minimizer.

\section{Control of the new weights}\label{sec:newweights}

We next show that \eqref{eq:inverse} holds for $v$ with an integral bound uniform as $r\downarrow0$ in this step. We give the argument at $C_i$. At a selected child and at an unselected label, respectively, set
\begin{equation}\label{eq:charts}
 (l_*,a_*)=(c r,r),\qquad (l_*,a_*)=(r^{\delta/8},1).
\end{equation}
Here $c>0$ is sufficiently small in the old family. In both cases $h_i/l_*\to0$.

\subsection{Outside the small annulus}
For $l\ge l_*$ tending to zero,
\begin{equation}\label{eq:chartconv}
 \frac{v(C_i+l\zeta)-U(C_i+l\zeta)}{l}=o(1)
\end{equation}
in $C^1$ on compact subannuli of $1/2<|\zeta|<2$. At a selected child \eqref{eq:holder} and \eqref{eq:localenergy} give on such an annulus in physical coordinates
\[
 \int |Dz|^p\le C J(z)^{p/2}(l^2+J(z))^{\delta/2}=o(l^2)
\]
by \eqref{eq:smallz}. The means in \eqref{eq:means} and Poincar\'e give \eqref{eq:chartconv} in $W^{1,p}$. At an unselected label this follows directly from \eqref{eq:remote}, since $r^{\delta/2}l^{-1-2/p}=o(1)$. To upgrade, subtract $U(C_i)$ from $v(C_i+l\zeta)$ and divide by $l$. The scaled right side $l\lambda_* |v(C_i+l\zeta)|^{p-2}v(C_i+l\zeta)$ is bounded in $L^8$ by these estimates. Use Lemma~\ref{lem:regular} and compactness of the corresponding rescalings of $U$ in $C^1$.

For $l=l_*$ it follows that $v$ has one sign on the outer circle of radius $l_*$ and
\begin{equation}\label{eq:circle}
 c' a_*\le |v|\le C a_* .
\end{equation}
Indeed at a child $U(C_i)=r(A_i+o(1))$ with $A_i$ separated from zero and the variation is $O(cr)$. At the other labels $u(P_i)\ne0$. Between this circle and the outside of a fixed small chart, $v_y$ stays bounded below by \eqref{eq:chartconv} and ordinary convergence at fixed radii. Integration along vertical segments, split at the inner ball, bounds the integral of $|v|^{-\xi}$ there.

\subsection{Down to the disk}
On $\epsilon_i=h_i/l_*<|\zeta|<1$ let $V=\pm v(C_i+l_*\zeta)/a_*$ with positive outer sign. We have
\begin{equation}\label{eq:scaled}
 -\Delta_p V=\lambda_* l_*^p V^{p-1},\qquad V\ge c_p (|\zeta|-\epsilon_i),
 \qquad \norm V_{W^{1,p}}\le C .
\end{equation}
In fact testing with the negative part proves nonnegativity since $\lambda_* l_*^p$ is below the first eigenvalue of the unit ball. Compare the supersolution with the radial $p$-harmonic interpolation from zero to a positive constant on the outer circle. Formula \eqref{eq:cut} gives the lower bound, with constant depending on the old family and $p$, and a strictly positive inward derivative at the inner boundary by regularity for each fixed disk. For the energy multiply the bound $C(l_*^2+J(z))$ from \eqref{eq:localenergy} by $l_*^{p-2}a_*^{-p}$ and use \eqref{eq:smallz} or \eqref{eq:remote}. Zero extension to the inner disk and \eqref{eq:circle} then give the claimed norm by Poincar\'e with boundary mean.

Use Lemma~\ref{lem:flux}, noting that $\lambda_*$ stays bounded away from zero by the outer Poincar\'e inequality. Reduce the absolute $\xi$ in \eqref{eq:inverse} so that $\beta_0=\xi/((p-1)\sigma)$ satisfies
$6\beta_0/(1-\beta_0)<1$ and $2p\beta_0<1$. In the scaled annulus $|\{d<b\}|\le C b$ for the distance $d$ to its boundary. By H\"older applied to \eqref{eq:flux}, and by \eqref{eq:scaled}, in physical coordinates
\begin{align*}
 \int_{B_{l_*}\setminus B_{h_i}} |Dv|^{-\xi}
     &\le C l_*^2(l_*/a_*)^\xi l_*^{-2p\beta_0},\\
 \int_{B_{l_*}\setminus B_{h_i}} |v|^{-\xi}
     &\le C l_*^2 a_*^{-\xi}.
\end{align*}
Both tend to zero in the two cases of \eqref{eq:charts}. The choice of $\xi$ uses only absolute bounds, so it precedes the final choice of $\delta$ in \eqref{eq:margin}.

\subsection{Stability of the coefficients}
On the old charts away from the insertion points the $C^1$ convergence, the strict patch conditions in Definition~\ref{def:adm} and the patch argument for \eqref{eq:inverse} give uniform inverse moment bounds. Combined with the preceding estimates these prove the first bound of \eqref{eq:inverse} for all new minimizers uniformly in the step. The geometric nonvanishing requirements in Definition~\ref{def:adm} persist on old charts by compactness, and in new charts by \eqref{eq:chartconv} and \eqref{eq:scaled}. In particular the local reverse estimate of \eqref{eq:inverse} holds on each fixed new family, with its own small-radius threshold.

Form $\rho_*,A_*,\mu_*$ from $v$ and extend them inside the new disks by the old coefficients. With $q$ as in Section~\ref{sec:form}, for some $\zeta_0>0$,
\begin{equation}\label{eq:diff}
 \norm{A_*-A}_q+\norm{\mu_*-\mu}_q=O(r^{\zeta_0}),
 \qquad \norm{\rho_*^{-1}}_q\le C .
\end{equation}
Indeed off the disks $v-u$ is $O(r^\omega)$ in $W^{1,p}$ for some $\omega>0$ by \eqref{eq:smallz} or \eqref{eq:remote}. Where either gradient has size below $r^\alpha$, the total area is $O(r^{\alpha\xi})$. Where the gradient difference exceeds $r^{\omega/2}$ the area is $O(r^{p\omega/2})$. Use the $L^{4q}$ bounds on these sets. Elsewhere the matrix difference is $O(r^{\omega/2-\alpha(1+\delta)})$ by differentiation, with $\alpha$ sufficiently small. The same argument works for the mass weight. The last estimate follows from $\delta q<p$.

This proves \eqref{eq:wgap} for each new minimizer, hence uniqueness by \eqref{eq:coercive}. It also gives the continuity assertions of Section~\ref{sec:form} at each fixed new stage. It remains to compute the change of $H$ and check the tangent conditions.

\section{The change in the quadratic form}\label{sec:quadratic}

Denote the bilinear form on the old domain with extended coefficients from \eqref{eq:diff} and eigenvalue parameter $\lambda_*$ by $\widetilde B_*$. On zero extensions it agrees with $B_v$. Let $w_*$ minimize the new quadratic problem. Its new weighted gradient norm is bounded uniformly as $r\downarrow0$ by coercivity on the moment kernel and comparison with the fixed dual test, using the uniform inverse moments in the step.

For $w+z'$ admissible on the new domain with bounded new weighted gradient norm we have $z'\in\Z$ on the old domain and
\begin{equation}\label{eq:compare}
 B_v(w+z',w+z')=H+\widetilde B_*(z',z')+o(\gamma).
\end{equation}
Indeed $\int\rho_* |Dw|^2$ is bounded by Lemma~\ref{lem:gain} and the inverse moments. Thus the same holds for $z'$ and \eqref{eq:weighted} with the extended weight gives a $W^{1,p}$ bound. The old mixed term vanishes by \eqref{eq:orth}. Its gradient change is bounded by
\[
 C\left(\int |A_*-A|^2 |Dw|^2\rho_*^{-1}\right)^{1/2}
   \left(\int\rho_*|Dz'|^2\right)^{1/2}
   = O(r^{\zeta_0})
\]
by \eqref{eq:diff} and $3/q+2/(2+\eta_0)<1$. The change on $w$ alone and the mass changes are bounded by positive powers of $r$ by the same estimates and the value bounds. Every such power is $o(\gamma)$.

Put $I_F(z')=p\int_F A_* Dz'\cdot Dz'$. On $\Z$ we have
\begin{equation}\label{eq:coerB}
 \widetilde B_*(z',z')\ge c I_D(z'),\qquad
 I_F(z')\ge p(p-1)\norm{Dz'}_{p,F}^2
           \left(\int_F\rho_*^{-p/\delta}\right)^{-\delta/p}.
\end{equation}
The second assertion is H\"older. For the first use it on $D$ and apply \eqref{eq:wgap}. The mass term differs from the old one by $o(1)\norm{Dz'}_p^2$ by \eqref{eq:diff}. The denominator uses the bounded new energy plus the old energy on the new disks, the latter tending to zero.

\subsection{Selected children}
Test with the same cutoff of $w$ as for the multiplier. The terms with $(\psi-1)Dw$ cost $o(\gamma)$ in squared weighted norm by bounded $Dw$ near the centers, the uniform inverse moments and the area $O_L(h_i^2)$. For the derivative of the cutoff use Lemma~\ref{lem:profile} where $D\Phi\ne0$. Its contribution at $C_i$ to $I_D(z')$ is
\[
 p(p-1)(h_i/r)^\delta |A_i|^{-\delta} b_i^2
 \int_{l_1<|\zeta|<L}|D\Phi|^{-\delta}|D\psi|^2+o(\gamma).
\]
The factor $p-1$ is the radial eigenvalue of $I-\delta e\otimes e$ in the limit. The mixed errors are negligible by Cauchy--Schwarz. The integral equals $\kappa/(\Phi(L)-\Phi(l_1))$ by the radial flux identity. Discard the nonpositive mass term in \eqref{eq:compare} for an upper bound. After taking the limit in $r$, let $l_1\downarrow1,L\uparrow\infty$. This gives the desired upper coefficient. Already with fixed $l_1,L$ it gives $H_*\le H+O(\gamma)$, so for $z'=w_*-w$, \eqref{eq:compare}--\eqref{eq:coerB} yield $I_D(z')=O(\gamma)$.

To retain the full coefficient in the lower bound we claim
\begin{equation}\label{eq:exteriorB}
 \widetilde B_*(z',z')\ge I_\B(z')-o(\gamma).
\end{equation}
As for \eqref{eq:exterior}, take weak $W^{1,p}$ and strong $L^4$ limits of $z'/\sqrt\gamma$ in the old family. The mass term divided by $\gamma$ converges by \eqref{eq:diff} and the old coefficient convergence. The exterior gradients have the same weak limit as the full gradients. By the second inequality of \eqref{eq:coerB} on the exterior, using the whole domain to bound the denominator, the limiting mass is absorbed there by \eqref{eq:wgap}. This proves \eqref{eq:exteriorB}.

Again the mean of $z'$ on a circle in a fixed interval of radii is $O(\sqrt\gamma)$. Its change down to $R_0$ is bounded by
\[
 C\sqrt\gamma\left(\int_{R_0<l<2l_0}|Dv|^\delta l^{-2}\dd\right)^{1/2}=o(1)
\]
by weighted Cauchy--Schwarz and \eqref{eq:localenergy}--\eqref{eq:resistance}. At radius $h_i$ the mean is $-b_i+o(1)$. On $F=B_{R_0}(C_i)\setminus B_{h_i}(C_i)$, \eqref{eq:cap}, \eqref{eq:coerB} and \eqref{eq:sharp} give
\begin{align*}
 I_F(z')&\ge p(p-1)
 \frac{(\kappa h_i^\delta (b_i^p+o(1)))^{2/p}}
      {(\kappa h_i^\delta r^p (|A_i|^p+o(1)))^{\delta/p}}\\
 &= p(p-1)\kappa (h_i/r)^\delta |A_i|^{-\delta} b_i^2+o(\gamma).
\end{align*}
In particular H\"older in \eqref{eq:coerB} loses no leading coefficient. Its denominator contains the sharp energy of the new minimizer. Summing over the antipodal pairs, \eqref{eq:compare} and \eqref{eq:exteriorB} now give
\[
 H_*=H+\gamma p(p-1)\sum_i k_i |x-z_i|^{p-2}+o(\gamma),
\]
which completes \eqref{eq:jets}.

\subsection{The other labels and separation at the origin}
At an unselected label use a logarithmic cutoff of $w$ from $l_*$ to $\sqrt{l_*}$ at every new center, zero inside $l_*$. On the transition the new weight is bounded above by \eqref{eq:chartconv}, so the squared weighted norm from the derivative of the cutoff is $O(1/|\log l_*|)$. The lost $Dw$ costs $o(1)$ by boundedness in the chart and the inverse moments on a shrinking set. By \eqref{eq:compare}--\eqref{eq:coerB}, $H_*-H=o(1)$ and $I_D(w_*-w)=o(1)$.

At all labels we now have $w_*-w\to0$ in $W^{1,p}$, hence in $C^1$ on a smaller fixed neighborhood of the origin by \eqref{eq:lin} and the local linear estimates. This neighborhood misses all current insertions and $u_y$ is bounded below there. The right sides of the linear equations have bounded $L^4$ norms by the uniform inverse moments, the $W^{1,p}$ bounds and the multiplier bounds from the dual tests. Thus the two strict derivative inequalities in \eqref{eq:m} persist.

At a selected child $(v-u)/r-xw\to0$ in $W^{1,p}$ by \eqref{eq:smallz}. The difference quotient satisfies a linear equation there with uniformly elliptic H\"older coefficients obtained by averaging the flux derivative on the segment from $Du$ to $Dv$, since $Dv\to Du$ uniformly. The source is bounded in $L^4$ by the value estimate, \eqref{eq:inverse} and
\[
 \big||v|^{p-2}v-|u|^{p-2}u\big|\le C |u|^{-\delta}|v-u|
\]
almost everywhere, using the $L^8$ bound of $(v-u)/r$. Local linear regularity as after \eqref{eq:orth} upgrades convergence on a smaller ball to $C^1$. Taking the ratio of derivatives proves \eqref{eq:tangents}. The new tangents are distinct by \eqref{eq:m}, and the old separations persist by compactness. This proves Proposition~\ref{prop:insert}.

\section{Starting families}\label{sec:initial}

We need a compact admissible family with just $t=0$, $S=0$ and opposite endpoint signs of $H$. We first give the circular construction. We use the standard positivity and simplicity of the first Dirichlet $p$-eigenfunction on a connected domain \cite[\S4]{Lin}. On a domain symmetric in both axes take the positive first function on the upper half, extend it oddly in $y$ and normalize by $L_y=1$. Simplicity gives evenness in $x$. Reflection of tests gives the eigen-equation on the full domain. Once \eqref{eq:wgap} holds, \eqref{eq:coercive} proves that this is the pinned minimum.

\subsection{A disk with four holes}
On the unit disk the first linear mode is radial and the next two modes, at eigenvalue $\lambda_\circ$, are
\[
 X_O=F(l)\cos\vartheta,\qquad Y_O=F(l)\sin\vartheta,
 \qquad F>0\quad(0<l<1)
\]
in polar coordinates. Here $F$ is a positive multiple of $J_1(j_{1,1}l)$ by separation of variables. The lowest eigenvalue at positive angular order increases strictly with that order by the radial Rayleigh quotient, and the first positive zero of $J_1=-J_0'$ lies between the first two zeros of $J_0$. Thus the gap after these three modes is strict and $F'(0)>0$.

Choose $\X,\Y$ by smooth symmetric cutoffs of $X_O,Y_O$ away from the axes, boundary, critical set of $Y_O$ and small neighborhoods of
\[
 (\pm1/2,0),\qquad (0,\pm1/2).
\]
Renormalize as in Section~\ref{sec:form}. The discarded sets can have arbitrarily small area since the critical set has measure zero by analyticity. The reserved ball at $0$ can be chosen as small as needed. For the upper tests of Lemma~\ref{lem:gap} use logarithmic cutoffs around the four points and the reserved ball. The limiting comparison for the linear modes is unaffected as these radii decrease. For the upper first mode the same cutoff, even in each variable, applies to $Y_O$. In particular its quotient stays strictly below $L$ for small holes and $p$ near $2$.

Remove disks of common radius $h_x$ at the two horizontal points and common radius $h_y$ at the two vertical points. For small $\epsilon>0$ vary the two radii by linear interpolation between
\begin{equation}\label{eq:initradii}
 (\exp(-1/\epsilon^2),\epsilon)\qquad\text{and}\qquad
 (\epsilon,\exp(-1/\epsilon^2)).
\end{equation}
For fixed $\epsilon$ the holes stay separated and their radii are bounded below. The upper and right halves are connected Lipschitz domains. Denote their first \emph{linear} eigenvalues by $\ell_y,\ell_x$, respectively. The half-domain functions extend by odd reflection across the cutting diameter.

\begin{lem}\label{lem:initialsign}
At the first endpoint of \eqref{eq:initradii},
\[
 \ell_y-\lambda_\circ\ge c/|\log\epsilon|,\qquad
 \ell_x-\lambda_\circ\le C\epsilon^2.
\]
At the second endpoint the roles of $x$ and $y$ are exchanged.
\end{lem}
\begin{proof}
Extend the vertically odd mode $v$ by zero into the holes, normalize in $L^2$ and take positive inner product with $Y_O$. The gap on the $y$-odd space, by splitting along $Y_O$ and its orthogonal complement, gives
\[
 \norm{v-Y_O}_{W^{1,2}}^2\le C(\ell_y-\lambda_\circ).
\]
At the upper vertical hole the circular mean of $v-Y_O$ at radius $\epsilon$ has absolute value bounded below. Its change to a surrounding circle in a fixed interval of radii is at most $C\sqrt{|\log\epsilon|}\norm{D(v-Y_O)}_2$ by radial Cauchy--Schwarz. On some such circle the mean is bounded by $C\norm{v-Y_O}_2$. This proves the first estimate.

For $\ell_x$ use $X_O$ with cutoffs from $\epsilon$ to $2\epsilon$ at the vertical holes, where $|X_O|\le C\epsilon$ on the transitions, and logarithmic cutoffs from $h_x$ to $\sqrt{h_x}$ at the horizontal holes. For their product $\chi$, testing the linear equation yields
\[
 \int |D(\chi X_O)|^2-\lambda_\circ\int|\chi X_O|^2
   =\int X_O^2|D\chi|^2=O(\epsilon^2).
\]
The mass tends to one. Rotation gives the other endpoint.
\end{proof}

At $p=2$ both half-domain eigenvalues tend to $\lambda_\circ$ uniformly over the interpolation as $\epsilon\downarrow0$, by cutoff comparison and inclusion. The gap \eqref{eq:wgap} holds by Lemma~\ref{lem:gap} at $p=2$. The minimizer $w$ is odd in $x$ and even in $y$ by uniqueness and the coordinate reflections. Thus the sign of $H$ at the endpoints equals the sign of $\ell_x-\ell_y$. For the positive sign use the right-half lower bound, and for the negative sign test with the right-half mode normalized by its nonzero $L_x$ moment.

Moreover $u_y(0),w_x(0)$ stay positive for $\epsilon$ small. Indeed as $\epsilon\downarrow0$ the normalized $u$ converge to $Y_O$ by the gap in the $y$-odd space. For $w$, test with $X_O$ with logarithmic cutoffs and normalized moment, giving $\limsup H\le0$. Coercivity on the moment kernel bounds the gradients, and the weak limit is $X_O$ by the gap on the $x$-odd space and normalization. The linear equations give $C^1$ convergence near $0$. Similarly $Du$ is nonzero on the density supports by interior convergence there. Fix $\epsilon$ sufficiently small for all these strict properties, with $8\pi\epsilon<b/2$.

\subsection{Passage to exponents below two}
We give the compactness details used for both outer geometries. As $p\uparrow2$, for any converging finite parameters the positive upper first functions converge to the corresponding linear ones. Normalize first in $L^p$ and use smooth approximation on the limiting half-domain and transport for the upper bound. For the lower bound use weak $W^{1,a}$ limits for $a<2$ and then $a\uparrow2$ as in Lemma~\ref{lem:gap}. The zero extensions have zero trace on the limiting Lipschitz half-domain. Compactness in fixed finite $L^q$ and simplicity give convergence of the eigenvalues and identify the limit. This permits the normalization by $L_y$. Lemma~\ref{lem:regular} gives convergence in $C^1$ up to the circles after odd extension through the diameter and reflection by inversion. The initial radii are bounded below for this fixed $\epsilon$.

There are six intersections of the nodal diameter with the boundary, two on the outer circle and two on each horizontal hole. At each, the reflected linear mode has a nonzero quadratic leading term with invertible Hessian. In local conformal coordinates map the circle and diameter to perpendicular axes by sending their other intersection to infinity. On the positive quadrant the first function is superharmonic and zero on both axes. It dominates a positive multiple of the product of the coordinates by comparison on a small quarter disk, using the Hopf lemma at the ends of its arc. The double odd extension is $C^2$ there by the Poisson equation with reflected Lipschitz conformal factor and H\"older right side. Oddness in both coordinates and the lower bound give the assertion. Inversion across the circle corresponds to the coordinate reflection in these charts.

For a linear leading gradient the ratio of the centered suprema at radii $l,l/2$ is two. Thus \eqref{eq:top} holds strictly for sufficiently small $T$ and centers sufficiently close to each intersection compared with $T$. Uniformity follows by compactness of the linear family and the local Poisson estimates in the conformal charts. Take $T$ small enough also for the Lipschitz conditions of Lemma~\ref{lem:doubling} on the inversion factors $b_1,b_2$. Equation \eqref{eq:top} persists by $C^1$ convergence. Away from these patches the limiting mode has nonzero gradient on the boundary and at each interior nodal point by the Hopf lemma on the upper half. These nonvanishings persist, by compactness and the nonvanishing on the density supports.

Consequently \eqref{eq:inverse} holds uniformly as $p\uparrow2$ on this initial family. The weights $\mu,\rho$ tend to one and $A$ to the identity in the required finite $L^q$ spaces after identification. Indeed there is almost everywhere convergence by nonvanishing almost everywhere of the limiting mode and gradient, and uniform integrability by \eqref{eq:inverse}. The compactness argument for Lemma~\ref{lem:gap} gives \eqref{eq:wgap}, since $\lambda$ lies strictly below $L$ in the limit. For $H$ the upper comparison follows by approximating the limiting form minimizer by smooth odd functions with corrected moments. For the lower comparison use \eqref{eq:weighted} and $A\ge(p-1)\rho I$ to bound the limiting squared gradient norm by the lower limit of the gradient integrals. The mass terms converge by compactness. This proves convergence of $H$ and identifies the limit of $w$. The local linear estimates for \eqref{eq:lin} near $0$ give $C^1$ convergence there. Thus the endpoint signs and \eqref{eq:m} persist. We have the required starting family.

\subsection{Rectangular alternative}\label{sec:rectangle}
One can instead use $O=(-s,s)\times(-1,1)$ without initial holes, for $s\in[1-\iota,1+\iota]$. The normalized modes are proportional to
\[
 \sin(\pi x/s)\cos(\pi y/2),\qquad
 \cos(\pi x/(2s))\sin(\pi y)
\]
with respective eigenvalues $\pi^2(1/s^2+1/4)$ and $\pi^2(1+1/(4s^2))$. Choose the densities by cutoffs in scaled rectangle coordinates as above, leaving the reserved ball around zero. The six patches are at the four corners and the two ends of the horizontal diameter. The explicit $Y_O$ has an invertible leading gradient there after odd reflection, giving \eqref{eq:top}. At $p=2$ the sign of $H$ at each endpoint is the sign of the difference of the displayed eigenvalues, by the same parity argument. At the square $w=X_O$ by the gap. Take $\iota$ small enough for \eqref{eq:m} and then $p$ close enough to $2$ for all strict inequalities by the preceding compactness proof. There are no initial radius constraints in this alternative. Thus for every such fixed $p$ one may take the total circumference of the holes arbitrarily small in a near-square rectangle.

\section{Realizing the binary tree}\label{sec:degree}

All exponent restrictions have been absolute or imposed on the initial compact family. We also impose the absolute smallness condition of Lemma~\ref{lem:decay} below. We now fix $p$ once and for all.

\subsection{The root}
For a sufficiently small scale $r$, choose the starting parameter with $H=-2p(p-1)\gamma$, by continuity and the opposite endpoint signs. Here $t=0$ and $S=0$. Freeze the starting domain. Use the insertion rule with two different abscissas, shifts $+1,-1$, and $x=0$ as the sole new displacement. Vary the two weights $k_+,k_-$ near $(1,1)$. By Proposition~\ref{prop:insert} the map $(S_*/(\gamma r),H_*/\gamma)$ is uniformly close to
\[
 \big(p(k_--k_+),\,p(p-1)(k_++k_--2)\big).
\]
The estimates are uniform over the initial parameter choices. Hence on a fixed small open box about $(1,1)$ this map has nonzero Brouwer degree at zero and no zero on the boundary. This gives one marked label with two free parameters.

\subsection{Splitting one label while retaining all others}
Suppose there are $N$ labels, constant over the parameters, and an admissible family on the closure of a bounded open set $U\subset\R^{2N}$. Suppose the continuous map $J$ of all $(S,H)$ pairs has nonzero degree at zero on $U$ and no boundary zero. Select one label and write $J=(S,H,J_{\rm rest})$ after reordering.

Fix a small product box $B_1\times B_2$ in the four input coordinates of Lemma~\ref{lem:split}, centered at the model zero of the derivative data, with the two weights positive and the value gap $g(1)-g(-1)$ strictly positive on the closure. For the next scale restrict to
\[
 U_r=\{y\in U:(S(y)/(\gamma r),H(y)/\gamma)\in B_1\}
\]
and take $U_r\times B_2$ as new parameter set. Insert the five pairs from Lemma~\ref{lem:split} according to \eqref{eq:holes} and replace $t$ by $t-r,t+r$. The centers and radii vary continuously over this parameter set by the regular nodal graphs and continuity from Section~\ref{sec:form}.

Compare the new map, with the two new pairs rescaled as in \eqref{eq:jets}, to the affine map of Lemma~\ref{lem:split} applied to $(S/(\gamma r),H/\gamma,k_a,k_{-a})$, together with $J_{\rm rest}$. The comparison map has nonzero degree. Indeed setting its first four components to zero prescribes the central weights and the target
\[
 (\gamma r\sigma_0,\gamma\eta_0',0)
\]
for $J$, where $(\sigma_0,\eta_0')$ is the center of $B_1$. This target is close enough to zero to have the old degree. All preimages in $U$ are in $U_r$. Excision, the product property and an invertible affine change of coordinates give the assertion.

The comparison map stays uniformly away from zero on the boundary as $r\downarrow0$. On a face of either box this follows by invertibility. On $\partial U$ within the restriction the selected pair is small, so $J_{\rm rest}$ is bounded away from zero by compactness. For $N=1$ this latter part is empty. By Proposition~\ref{prop:insert} the actual rescaled map differs by $o(1)$ uniformly on the closure. Thus the straight homotopy preserves degree. Undoing the positive rescalings gives the induction hypothesis for $N+1$ labels. In particular the changes at unselected labels need only tend to zero, even if much larger than the selected multiplier scale $\gamma r$.

The new family is admissible for small $r$. By the value formula and the choice of the boxes the new sibling values differ by at least $c_\familyc\gamma r^2>0$ throughout the closed parameter set.

\subsection{Preserving separation}
Split the leaves in breadth-first order, one per step. Index the splits by $j\ge1$, and denote a uniform positive lower bound on the sibling gap at split $j$ by $d_j$. At every later split $k$ require the absolute change from each label value to each successor value, including a retained label, to be less than
\begin{equation}\label{eq:budget}
 \min\big(\{2^{-k}\}\cup\{2^{-(k-j+3)}d_j:1\le j<k\}\big).
\end{equation}
The comparison is at the same old parameters, using the projection that drops the two newly introduced weights. These are finitely many demands at step $k$, possible by Proposition~\ref{prop:insert}. Each side of a split loses at most $d_j/8$ along a path. Thus any two leaves diverging there have value gap at least $3d_j/4$ for every subsequent parameter choice.

Take the displacements summable with sum less than $t_0$, each less than one quarter of its predecessor. Choose all insertion charts at each new step inside a ball centered at zero of radius less than half the preceding minimum distance from any disk to zero, uniformly over the old closed parameter set. This choice is possible before selecting $r$ by \eqref{eq:m}. Finally require the sum of the circumferences introduced at the root and the splits to be less than $b/2$ by imposing a geometric budget. At each finite stage there is a joint zero, so all current leaves give genuine eigenvalues on the same finite domain by \eqref{eq:S}.

\section{One domain and the position of the eigenvalues}\label{sec:limit}

\subsection{The limiting domain}
Choose a joint zero at each finite stage. Pass to a diagonal subsequence along which every finite prefix of parameters converges. The limit of a prefix lies in its closed parameter set since later closed sets project into the earlier ones. Retain all disks determined by these limiting prefixes. Finite separations persist. The only accumulation point is $0$, by uniform confinement of the tails. Removing the disks and $0$ from the outer domain gives an open connected set $\Omega$. Indeed any two points lie outside some small closed ball separating a tail from all preceding disks. The outer domain with that ball and the finitely many preceding disks removed is path connected.

For every infinite path $e\in\{0,1\}^{\mathbb N}$ take its current leaf along the chosen subsequence. The label tends to a number $t_e$ by summability. Its value tends to $\lambda_e$ as follows. Compare first with an ancestor at a fixed stage evaluated at the corresponding parameter prefix. Pass to the prefix limit by continuity and bound the remaining tail by \eqref{eq:budget}. These bounds are uniform in paths. The approximations at a fixed stage are locally constant on path space, so $e\mapsto(t_e,\lambda_e)$ is continuous. Two paths diverging at split $j$ have values at least $3d_j/4$ apart.

We verify the convergence of eigenfunctions since the older holes can move with the parameters. For any sequence of paths tending to $e$ and indices tending to infinity along the subsequence, extend the corresponding finite minimizers by zero to $O$ and take a weak $W^{1,p}_0(O)$ and strong $L^p$ limit $v$. It has moments $1,t_e$. It vanishes inside every limiting disk since each compact subset of the interior is eventually deleted. The trace characterization on each finite perforated domain gives membership in its zero-boundary Sobolev space.

In fact $v\in W^{1,p}_0(\Omega)$. First truncate $v$ at a finite height. Multiply the result by a cutoff vanishing in $B_l(0)$ and equal to one outside $B_{2l}(0)$ with $p$-energy $O(l^{2-p})$. For each $l$ the product vanishes near all but finitely many deleted disks. Approximate in the corresponding finite domain, multiplying the approximants by a second cutoff supported away from the tail and equal to one on the support of the product. Let $l\downarrow0$, then remove the truncation. Conversely every compactly supported smooth test on $\Omega$ is eventually admissible by finite prefix convergence and confinement of the tail.

For any centrally odd competitor in $\Omega$ with moments $1,t_e$, approximate by odd compactly supported smooth functions. Correct the two moments to those of the varying finite labels with the fixed dual tests. A diagonal choice gives a strongly converging sequence of competitors on the varying domains. Minimality and lower semicontinuity now give
\[
 R(v)=\lambda_e=\min\{R(f): f\in V(\Omega),\ L_y(f)=1,\ L_x(f)=t_e\}.
\]
Thus the gradient norms converge, and the convergence is strong in $W^{1,p}$. Passing to the limit on compactly supported tests proves \eqref{eq:eig}. For uniqueness use \eqref{eq:coercive} on the finite domains with a recovery sequence for any other minimizer at $t_e$. The energy difference tends to zero. The uniform bounds apply by Lemma~\ref{lem:gap}. Thus the limit $u_e=v$ is unique. This argument for varying paths gives continuity of $e\mapsto u_e$ in $W^{1,p}_0(\Omega)$, by approximating along each path by arbitrarily late finite representatives.

\subsection{The accumulation point of the holes}
\begin{lem}\label{lem:decay}
For $2-p$ absolutely small the zero extensions $u_e$ are continuous at the origin, uniformly in $e$. They depend continuously on $e$ in the uniform norm.
\end{lem}
\begin{proof}
Write $u=u_e$ and $I(l)=\int_{B_l(0)}|Du|^p$. Test with $\chi^p u$ for a radial cutoff from $l/2$ to $l$. By Young's inequality and Poincar\'e,
\begin{align*}
 I(l/2)&\le C l^{-p}\int_{B_l\setminus B_{l/2}}|u|^p+C\lambda_e\int_{B_l}|u|^p\\
 &\le C(I(l)-I(l/2))+C\lambda_e l^p I(l).
\end{align*}
The zero extension has mean zero on the whole annulus and ball by central oddness. The Poincar\'e constants on the unit scale are bounded for $p$ near $2$. Thus $I(l/2)\le\theta_0 I(l)$ for small $l$ with absolute $\theta_0<1$, giving $I(l)\le C l^\alpha$ for an absolute $\alpha>0$. Take $\delta<\alpha$.

The local power iteration gives
\[
 \norm u_{\infty,B_{l/2}}^p\le C l^{-2}\int_{B_l}|u|^p
      \le C l^{\alpha-\delta}.
\]
Indeed after scaling to the unit ball use $\chi^p |u|^{q-p}u$ for $q\ge p$, first truncating the factor $|u|^{q-p}$ at finite height. Young's inequality and passage in the truncation bound the $p$-energy of $\chi |u|^{q/p}$ by
$C q^p(1+\norm{D\chi}_\infty^p)\int_{\supp\chi}|u|^q$ in scaled notation. These are zero-boundary tests regardless of the holes. Apply the $2p$ Sobolev inequality by zero extension and double $q$ using radii $1/2+2^{-j-1}$, $j\ge0$. The last inequality in the display uses Poincar\'e again. This proves uniform decay at zero. Elsewhere a finite covering away from any neighborhood of zero, Lemma~\ref{lem:regular} and reflection give equicontinuity and pointwise zero boundary values. Together with $L^p$ continuity in $e$ this proves the lemma.
\end{proof}

\subsection{Nodal domains and the genus gap}
Let $(u,\lambda,t)$ refer to either a finite leaf at a joint zero or a limiting triple. Central oddness gives both signs and pairs the nodal domains by inversion. If there were more than two domains, restrictions to four distinct ones would span a four-dimensional space on which $R$ is identically $\lambda$ off zero. This space meets $\Z_0$ nontrivially, contradicting \eqref{eq:gap}.

Here the restrictions extended by zero are admissible even on the limiting domain. For a positive component, approximate $u^+$ in $W^{1,p}_0$ by smooth compactly supported functions, take their positive parts and cap them by $u^+$. Convergence persists by continuity of lattice operations. For each capped function subtract a positive threshold and take the positive part. The restriction of this truncation to the chosen component has compact support there by continuity of $u$. Pass first to zero threshold and then to the approximant limit, also on gradients. Apply the same construction to $-u$ for negative components. Testing \eqref{eq:eig} with each restriction gives the claimed quotient by disjointness.

We also have the full-space characterization
\begin{equation}\label{eq:codim}
 \lambda=\min\{R(f):f\ne0,\ L_0(f)=0,\ L_x(f)=tL_y(f)\}.
\end{equation}
Indeed $u$ is admissible. A strict improvement has $L_y(f)\ne0$ by \eqref{eq:gap}. Normalize to $L_y(f)=1$, so the competitor bound of Lemma~\ref{lem:gap} applies. At a finite leaf \eqref{eq:coercive} excludes such an improvement. In the limit use full-space smooth approximants on $\Omega$, correct $L_0$ with the even test of Section~\ref{sec:form}, and correct the two remaining moments to those of the finite leaf with the odd tests. All corrections tend to zero. Apply \eqref{eq:coercive} on the varying domains and pass to the limit.

The normalized circle in the span of $u^+,u^-$ has genus two and constant quotient $\lambda$. Every compact symmetric set of genus at least three meets the subspace in \eqref{eq:codim}, since otherwise $(L_0,L_x-tL_y)$ gives a continuous odd map to $\R^2\setminus\{0\}$. Consequently
\[
 \Lambda_2\le\lambda\le\Lambda_3.
\]
The map $e\mapsto\lambda_e$ is a homeomorphism onto its image by compactness and separation. Restrict to a nonempty cylinder missing the at most two endpoint preimages. Its image is a Cantor set in the open gap. Normalize the corresponding functions in $L^p$, preserving both continuities. This proves Theorem~\ref{thm:main}.

For Theorem~\ref{thm:finite} take $n+2$ leaves at a finite joint zero. By \eqref{eq:budget} their values are pairwise distinct, so at least $n$ lie in the open gap. We used four initial disks, four for the root, and ten for each of $n+1$ splits. This gives $10n+18$ holes, with total circumference below the prescribed budget.

\end{document}